\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=24mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,array,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{174451}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,
  pdftitle={Queen domination on the even boards of orders 66 through 82},
  pdfauthor={Sławomir Dubiel},pdfsubject={Ordinary queen domination and reproducible lower bounds}}
\newcommand{\shead}[1]{\par\medskip{\large\bfseries #1}\par\nobreak}

\newcommand{\zdoi}[1]{\href{https://doi.org/10.5281/zenodo.#1}{10.5281/zenodo.#1}}
\newcommand{\ext}[2]{\href{https://hexagonmath.org/#1}{#2}}
\newcommand{\pstart}[1]{\clearpage\section{#1}}
\newcommand{\q}{\gamma(Q_n)}
\newcommand{\witness}[4]{\par\smallskip{\bfseries Order #1}\quad
  \(s=#2,\ (u,v)=#3\)\par\nobreak{\small\ttfamily\raggedright #4\par}}
\begin{document}
\thispagestyle{plain}
{\LARGE\bfseries Queen domination on the even boards\\[2pt] of orders 66 through 82\par}
\vspace{3mm}
{\large Sławomir Dubiel}\quad Independent\\
\href{mailto:slawomir.dubiel@gmail.com}{slawomir.dubiel@gmail.com}\hfill 3 December 2026

\shead{Abstract}
For each even integer \(n\) from 66 through 82, the minimum number of queens that dominate an \(n\) by \(n\) chessboard is \(n/2+1\). We bring together nine published computations, give explicit optimal placements, and describe how to reproduce their lower bounds. The case generators use the frame of outermost empty rows and columns. Geometric reductions leave 586,279 Boolean satisfiability instances across the nine boards. Every retained instance has a checker-accepted refutation. We distinguish the original checks from subsequent replays and identify the evidence for each board. A recent classification by Davies gives the same nine values by a separate argument.

\section{The nine minima}
Let \(Q_n\) have a vertex for each board square. Two distinct vertices are adjacent when they share a row, column or diagonal. A set dominates if every square belongs to the set or is adjacent to a member. Its least possible size is \(\q\). Queens in a dominating set may attack each other.

\begin{center}
\begin{tabular}{rrrrl}\toprule
Order \(n\)&Excluded size \(k\)&\(\q\)&Retained cases&Board-specific proof record\\\midrule
66&33&34&50,086&\zdoi{24689170}\\
68&34&35&41,286&\zdoi{24707692}\\
70&35&36&55,155&\zdoi{24707719}\\
72&36&37&58,221&\zdoi{24715301}\\
74&37&38&71,758&\zdoi{24716021}\\
76&38&39&60,476&\zdoi{24724558}\\
78&39&40&78,020&\zdoi{24739147}\\
80&40&41&82,935&\zdoi{24741762}\\
82&41&42&88,342&\zdoi{24770545}\\\midrule
&&Total&586,279&\\\bottomrule
\end{tabular}
\end{center}

These are nine terms of the sequence defined in \href{https://oeis.org/A075458}{OEIS A075458}. For each \(n=2k\), Section~6 gives \(k+1\) queens covering the board. The computation rules out \(k\) queens. Any smaller dominating set could be enlarged to size \(k\), preserving coverage, so these two facts give the stated minimum. The intervening odd orders require different arguments.

Davies's December 2026 classification gives a short alternative lower bound. His list of even orders admitting \(n/2\) queens is \(2,4,6,10,12,18,30,130,238\). None falls in the table. The nine deposits preserve direct computational proofs for individual orders. This article consolidates those records. \ext{2612.00256v2}{[Davies, version 2]}

\pstart{Partition by empty lines}
Fix \(n=2k\) and a hypothetical dominating set of exactly \(k\) distinct queens. Index columns by \(x\) and rows by \(y\) from 0 to \(n-1\). Lines in the four families have indices \(y,\ x,\ y-x,\ x+y\), respectively (the encoder shifts the difference index by \(n-1\) for array storage). Write \(d_R,d_C,d_T,d_S\) for \(k\) minus the number of occupied lines in each family. Every queen contributes one incidence to every family, so all four deficits are nonnegative. Two queens in one row are allowed and contribute to \(d_R\).

\shead{The perimeter budget}
There are \(k+d_R\) empty rows and \(k+d_C\) empty columns. The outermost two of each bound a rectangle, the \emph{frame}; denote its extreme columns by \(a,b\) and rows by \(c,d\). Every row or column outside this rectangle is occupied by the definition of the extremes. Thus its exterior is already covered. The squares on the frame perimeter at intersections of two empty orthogonal lines must be covered diagonally. There are exactly
\[
  2(k+d_R)+2(k+d_C)-4
\]
such squares. The four corners occur in both counts and are subtracted once. A diagonal meets the perimeter of a nondegenerate rectangle in at most two squares. There are \(2k-d_T-d_S\) occupied diagonals in the two families. Comparing demand with capacity gives
\[
             d_R+d_C+d_T+d_S\leq 2.
\]
All these frames are nondegenerate since there are at least \(k\) empty lines in each orthogonal family. The inequality alone leaves 15 ordered deficit tuples, before any other restrictions.

\shead{A complete case key}
Use the four margins, the ordered four deficits and the number \(z_0\) of queens on even-coloured squares. If the frame is square, two bits record which of its corner-to-corner diagonals are occupied. The irrelevant bits use a single fixed value in a nonsquare frame. A placement determines a unique exact key. Enumerate the admissible keys, including both colour orientations when they differ.

The eight rotations and reflections of the board act on the whole key. A reflection may exchange colours and a rotation may exchange the diagonal families. Taking the least transformed key retains a representative of every orbit. Any extra symmetry-breaking condition inside a case uses only its stabilizer, the group of isometries fixing that full key. In particular, a placement with eight distinct orientations still has a representative.

Rostami's \emph{Hint and Conquer} uses the extremal empty-line box to split the search. Davies refined such cases by occupied-line deficits. Chan separated the frame bounds by square colour for even boards. The nine records use this line of work, together with the structural theorems below. The sources and implementations are identified in Section~8.

\pstart{Necessary conditions before SAT}
\shead{The two colours}
Colour \((x,y)\) by the parity of \(x+y\); put \(z_1=k-z_0\). For odd \(k\) at the orders considered here, a monochromatic half-size set would satisfy the necessary condition from Weakley's Proposition~13 and Theorem~18
\[
 d^2+(k-1)e^2=k(k^2+2)/3,\qquad d,e\in\{1,3,\ldots,k\}.
\]
The entire finite calculation is shown by the following bounds and counts. Testing each ordered pair against the displayed equality suffices.

\begin{center}\begin{tabular}{rrrrr}\toprule
\(n\)&\(k\)&Right-hand side&Pairs tested&Matches\\\midrule
66&33&12,001&289&0\\70&35&14,315&324&0\\74&37&16,909&361&0\\
78&39&19,799&400&0\\82&41&23,001&441&0\\\bottomrule
\end{tabular}\end{center}

Weakley's bound \(\lvert z_0-z_1\rvert\leq2\) for a bichromatic half-size cover therefore leaves \(\{(k-1)/2,(k+1)/2\}\) as the unordered pair of counts at these orders. When \(k\) is even here, Weakley's Theorem~17 excludes the monochromatic case. An orthodox set would occupy all \(k\) rows of some parity and all \(k\) columns of some parity, which would force every queen to the same colour. Neuhaus's Lemma~4.4 for the nonorthodox case then gives \(z_0=z_1=k/2\). These deductions are the ones used by the computations.

\shead{A joint parity test}
Split the empty rows and columns by parity. If the respective counts are \(r_i,c_j\), their product consists solely of squares of colour \(q=i\mathbin{\oplus}j\), each requiring a diagonal. Let \(L_q\) count distinct occupied diagonals of that colour in the two families. For \(r_i,c_j\ge2\) the extremal rows and columns of this product give \(2r_i+2c_j-4\) boundary squares. Hence \(L_q\ge r_i+c_j-2\). If one positive dimension is 1, each diagonal meets the product at most once and \(L_q\ge r_ic_j\). An empty product adds no demand.

If \(A,B\) count queens in even rows and even columns, and \(E\) counts those in both, then \(2E=z_0-k+A+B\). The four cell counts \(E,A-E,B-E,k-A-B+E\) must be nonnegative integers. The filter requires one set of counts satisfying all constraints together. This avoids combining incompatible favourable counts from different profiles.

For even \(k\), Howe, Huffman, Kohlmeyer and Kruer give a further identity in doubled centred coordinates \(X_i=2x_i-(n-1)\) and \(Y_i=2y_i-(n-1)\):
\[
       k\sum_iX_iY_i=(4k-3)\left(\sum_iX_i\right)\left(\sum_iY_i\right).
\]
The even-\(k\) records bound the two sides using the occupied exterior lines and the allowed interior coordinates. Q82 instead adds a common-maximum odd-gap test; it removes 11,140 of 99,482 candidate keys. Each board record specifies the filters actually used at that order.

\pstart{From the frame to a refutable formula}
For each surviving key, introduce a variable for every candidate queen square and an occupancy variable \(D_\ell\) for every relevant row, column or diagonal. Set \(D_\ell\) equivalent to the disjunction of its supporting queen variables. Coverage is the disjunction of the four line occupancies through a square. Frame sides, exterior lines, deficit counts, colours and applicable corner bits are imposed for this case. Since the deficit sum is at most two, at least one family has zero deficit. Exactly \(k\) occupied lines and at most one queen per line in such a family give exactly \(k\) queens. Other families admit repetitions according to their deficits.

\shead{Accounting for unused diagonal capacity}
The board papers describe refinements of Chan's frame and side bounds. The following identity explains the link to the Boolean constraints. Let \(X\) be the entire perimeter, or the two vertical sides when width is at least height, or the two horizontal sides when height is at least width. Fix one square colour \(q\). Count each square of \(X_q\) once. Write \(m_\ell=|\ell\cap X_q|\) for an eligible diagonal of colour \(q\), and set \(b=2\) on the perimeter and \(b=1\) on the selected pair of sides. Let \(O_p\) mean that an occupied orthogonal line covers \(p\); write \(T_p,S_p\) for the diagonal occupancies there. The number of points requiring a diagonal is \(N_q=\sum_{p\in X_q}(1-O_p)\). The unused capacity is
\begin{align*}
W_q(X)
 &=\sum_\ell\max(b,m_\ell)D_\ell-N_q\\
 &=\sum_\ell\max(0,b-m_\ell)D_\ell\\[-2pt]
 &\quad+\sum_{p\in X_q}\bigl(O_pT_p+O_pS_p+(1-O_p)T_pS_p\bigr).
\end{align*}
To verify the identity, count \(\sum_\ell m_\ell D_\ell\) by squares. If \(O_p=1\), every diagonal hit contributes to waste. If \(O_p=0\), coverage forces at least one of the two diagonals, and only the second hit contributes to waste. On a square frame a corner-to-corner diagonal can hit both selected sides; the factor \(\max(b,m_\ell)\) includes its extra capacity.

All terms in this decomposition are nonnegative. An upper bound of zero therefore forbids each waste event individually. Positive bounds use a cardinality constraint over the events, counting repeated contributions with their multiplicity. For sound pruning, the cap imposed in a case must be at least the waste of every true placement consistent with the key. The board papers give the profile maxima and the actual encoder's treatment of zero caps, line intervals and auxiliary variables. A relaxation admitting additional profiles can weaken a bound without removing a true placement.

\shead{What a refutation proves}
A hypothetical cover has a canonical key. The mathematical exclusions preserve such a key, and its actual occupancies, with the corresponding counter values, extend to a satisfying assignment of the retained formula. A checked refutation for every retained formula excludes the cover. Each implication in this argument is needed: the checker sees clauses and a proof, while the key enumeration and the relation between clauses and chess moves are separate mathematical obligations.

\pstart{What was checked}
The counts below refer to the final set of required cases for each board. A production check means a proof checker accepted a refutation against that case's SAT formula. A separate replay regenerates the formula and checks an archived or newly generated certificate. Checking an archive against a list of hashes verifies file integrity; it does not execute a proof checker. These distinctions matter when comparing the records.

\begin{center}\small
\begin{tabular}{rrrrl}\toprule
Order & DRAT & LRAT & Total & Additional certificate replay reported\\\midrule
66&50,086&0&50,086&All 50,086\\
68&41,286&0&41,286&All 41,286\\
70&55,155&0&55,155&All 55,155\\
72&58,221&0&58,221&All 58,221 (updated record)\\
74&71,758&0&71,758&Archive integrity audit reported\\
76&60,476&0&60,476&12 sampled cases\\
78&78,020&0&78,020&12 sampled cases\\
80&45,996&36,939&82,935&12 sampled cases\\
82&0&88,342&88,342&2 sampled cases\\\midrule
Total&460,998&125,281&586,279&\\\bottomrule
\end{tabular}\end{center}

Q66 illustrates why an attempt count can exceed the required case count. There were 60,796 canonical branches before the final parity filter. That filter excluded 10,710, including 3,711 already refuted by the solver. Hence 53,797 accepted production refutations included 3,711 subsequently redundant proofs. The required \(60{,}796-10{,}710=50{,}086\) appear once in the table. The separate replay rebuilt every required CNF byte for byte and verified the archived DRAT proofs.

At Q74 the reported ZIP audit covered 287,037 files. All 71,758 production certificates had been checked; a completed second proof replay for every one of them is not claimed here. The Q76 and Q78 archive audits covered 241,970 and 312,145 files, respectively. Their separate 12-case checks are explicitly samples. The nine-row totals count neither file audits nor repeated checks as additional cases.

At Q80 the original proof stream was mixed. The compact package's procedure can generate fresh DRAT refutations even for a formula originally checked with LRAT. A new accepted proof of the same formula establishes the same case result, although its byte string and proof format may differ.

\shead{Storage and reproduction cost}
The Q78 record provides numbered parts for a 43.47\,GB full archive. Its DRAT payload before compression occupied 108.42\,GB. The Q80 and Q82 compact ZIPs occupy 31.54\,MB and 33.65\,MB, respectively, whereas the corresponding original proof streams totalled 204.57\,GB and 259.47\,GB. A compact index leaves the cost of generating new proofs to the verifier. These are decimal file sizes reported for the individual boards.

\pstart{Coordinate catalogue for the upper bounds}
Use zero-based coordinates, with \(x\) the column and \(y\) the row. Each entry gives \(s\), an extra square \((u,v)\), and a sequence \(r_0,\ldots,r_{k-1}\), to be read from left to right across any line break. The actual set is
\[
       \{(s+2i,r_i):0\le i<k\}\ \cup\ \{(u,v)\}.
\]
These constructions come from Section~5 of Östergård and Weakley [1]. The public index translates them into zero-based coordinates, reproduced here in its third version. Their regular \(x\)-coordinates impose no restriction on the lower-bound search. \zdoi{24770621}

\witness{66}{1}{(8,59)}{28 50 16 26 32 14 52 58 0 4 34 54 12 62 22 40 30\\
24 38 46 8 2 60 10 20 42 48 6 56 64 36 18 44}
\witness{68}{1}{(44,48)}{39 33 27 13 7 45 59 9 67 61 47 25 3 51 37 43 29\\
23 17 31 11 1 63 57 15 65 53 5 19 41 35 49 55 21}
\witness{70}{0}{(49,53)}{22 40 20 32 38 8 62 56 50 64 60 12 6 0 36 48 44 26\\
14 34 28 42 54 16 10 4 66 2 58 52 46 68 30 24 18}
\witness{72}{0}{(57,69)}{26 44 14 8 46 56 30 68 6 52 70 16 10 54 50 0 32 38\\
66 22 28 34 40 4 62 12 60 20 2 64 58 36 42 48 18 24}
\witness{74}{0}{(53,57)}{22 44 58 36 16 56 6 24 14 68 54 4 48 42 66 20 2 30 62\\
50 40 60 32 38 12 8 26 0 70 64 10 28 18 52 46 72 34}
\witness{76}{1}{(44,44)}{7 23 33 51 65 19 9 63 53 71 61 41 17 59 39 15 1 25 35\\
11 43 37 69 29 5 55 13 67 73 3 75 49 45 31 57 47 21 27}
\witness{78}{0}{(41,59)}{8 18 28 34 60 14 68 62 48 56 64 22 4 66 42 6 24 70 46 10\\
26 36 50 44 38 12 0 74 16 2 72 58 52 30 20 54 40 76 32}
\witness{80}{1}{(42,42)}{15 19 25 39 17 71 65 27 73 55 13 63 69 11 47 79 21 33 43 49\\
23 29 5 75 53 41 77 3 9 61 1 7 59 31 37 67 45 51 57 35}
\witness{82}{1}{(66,0)}{19 65 31 49 15 69 47 61 29 73 11 17 3 77 67 13 37 43 53 9 33\\
39 75 5 63 35 41 55 79 57 23 1 7 21 71 81 59 25 51 45 27}

The Hexagon source ZIP includes \texttt{anc/witnesses.json} and \texttt{anc/check\_witnesses.py}. Run \texttt{python3 anc/check\_witnesses.py} to verify all nine upper bounds.

\pstart{Reproducing the two bounds}
\shead{Check the witnesses directly}
Given the set \(P\) for one entry, the following function checks the witness without using an encoder, geometric reduction or solver. The intended input supplies each coordinate pair as a tuple of integers. For each square it compares only the four defining attack relations of a queen.

\begin{small}
\begin{verbatim}
def covers_board(n, pairs):
    queens = set(pairs)
    if len(queens) != n // 2 + 1:
        return False
    if not all(0 <= u < n and 0 <= v < n for u, v in queens):
        return False
    return all(
        any(x == u or y == v or abs(x-u) == abs(y-v)
            for u, v in queens)
        for y in range(n) for x in range(n)
    )
\end{verbatim}
\end{small}
Expanding Section~6 gives 342 distinct positions counted across the nine boards. Checking every board square in this way verifies all 49,524 coverage tests. This upper-bound calculation can be reproduced without downloading a certificate archive.

\shead{Reproduce the lower bound for a chosen order}
\begin{enumerate}\setlength{\itemsep}{3pt}
\item Open the board-specific version DOI on page~1 and follow the instructions in its proof package. For a multipart archive, use the deposit's ordered parts manifest and compare the part and reconstructed-file checksums. The version DOI identifies a fixed release.
\item Rebuild the generator and tools from the archived sources or use the supplied compatible tools. Reproduce the ordered keys and compare them to the published case manifest. The board-specific papers describe the exclusion proofs and controls underlying this step.
\item For each required key regenerate its exact CNF, using the recorded options. Where the record supplies a model checksum, compare it before checking any proof. Preserve the correspondence between key, formula and checker output.
\item For a full proof archive, feed each archived proof and its corresponding formula to the documented checker. For a compact archive, run its resumable procedure to produce and check fresh proofs. Use the proof format and checker specified for the chosen mode.
\item Compare verified keys with the entire required key set, including the total on page~1. A timeout, an unchecked solver response or a missing key leaves that replay incomplete. Samples can test the toolchain before a full run.
\end{enumerate}

The collective dataset provides the coordinates and directs readers to each proof deposit. Its concept DOI follows later versions; for these results the fixed citation is version~3. \zdoi{24741085}\quad \zdoi{24770621}

\pstart{Provenance and references}
The Hetman computations adapt the published geometry of the frame method. Line-occupancy variables and proof-producing SAT for queen domination are described by Rostami and Bright [4]. The geometric split by outermost empty lines is explicit in the \emph{Hint and Conquer} release [5]. Davies [6] refined it with deficits, and Chan [7] developed colour-specific frame reductions. Hetman implemented the constraints from their mathematical descriptions. The individual records document the encoder, further filters, symmetry conventions and proof-checking tools used at each order.

Davies subsequently reported independent computational proofs for orders 66, 68, 70 and 72 and a determination for order 74 [9]. His later preprint [10] classifies all even boards admitting a half-size cover and, using explicit upper bounds, gives ordinary and independent domination numbers at every even order through 240. This provides a separate argument for the values reported here. Independent domination additionally requires that no two chosen queens attack each other; the nine searches in this article concern ordinary domination.

\shead{Sources}
\begingroup\small\setlength{\parskip}{3.5pt}
\newcommand{\entry}[2]{\par\noindent\hangindent=7mm\hangafter=1\makebox[7mm][l]{[#1]}#2}
\entry{1}{P. R. J. Östergård and W. D. Weakley. \emph{Values of domination numbers of the queen's graph}. Electronic Journal of Combinatorics 8, R29 (2001). \href{https://doi.org/10.37236/1573}{doi:10.37236/1573}.}
\entry{2}{W. D. Weakley. \emph{Queen Domination of Even Square Boards}. Electronic Journal of Combinatorics 29(2), P2.50 (2022). \href{https://doi.org/10.37236/10617}{doi:10.37236/10617}.}
\entry{3}{S. Neuhaus. \emph{Eigenschaften kleinster dominierender Mengen und Dominanzzahlen von Damengraphen}. Doctoral thesis, University of Cologne (2009), §4.1. \href{https://kups.ub.uni-koeln.de/2916/}{Repository record}.}
\entry{4}{T. Rostami and C. Bright. \emph{Queen Domination by SAT Solving}. \href{https://arxiv.org/abs/2508.11945v2}{arXiv:2508.11945v2} (2026).}
\entry{5}{T. Rostami, \emph{Gamma} project. \emph{Hint and Conquer: New Queen Domination Numbers by SAT Solving}. Manuscript and implementation (2026). \href{https://github.com/TahaRostami/Gamma/tree/61990d94c095d8241f2b6b976e762c883bf09d84}{Release 61990d9}.}
\entry{6}{J. Davies. \emph{\(\gamma(Q_{35})=19\) and certified queen domination numbers up to \(n=46\)}. \ext{2611.00830v1}{Hexagon 2611.00830v1} (2026).}
\entry{7}{E. Chan. \emph{Color-split frame reductions for queen domination on even boards of sizes 50 through 64}. \ext{2611.01169v1}{Hexagon 2611.01169v1} (2026).}
\entry{8}{W. Howe, G. Huffman, J. Kohlmeyer and L. Kruer. \emph{The domination number of the \(48\times48\) queen's graph}. \ext{2611.00974v1}{Hexagon 2611.00974v1} (2026).}
\entry{9}{J. Davies. \emph{Certified queen domination numbers up to \(n=74\)}. \ext{2612.00146v2}{Hexagon 2612.00146v2} (2026).}
\entry{10}{J. Davies. \emph{Dominating \(n\times n\) chessboards with \(n/2\) queens}. \ext{2612.00256v2}{Hexagon 2612.00256v2} (3 December 2026).}
\entry{11}{S. Dubiel. \emph{Queen domination numbers and witnesses}. Version 3, Zenodo (2026). \zdoi{24770621}. The nine individual deposits are linked on page~1. The earlier account of the order-72 computation is \emph{A computer-assisted determination of the queen domination number of the 72 by 72 board}, \ext{2612.00101v1}{Hexagon 2612.00101v1} (2026).}
\endgroup

{\small\textbf{Author and tools.} Sławomir Dubiel, Independent. OpenAI Codex assisted with source research, implementation, checks and preparation of the manuscript.}
\end{document}